\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=MidnightBlue,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={All enumerable integral images in one genus of smooth quartics}}
\microtypesetup{expansion=false}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=2.1em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{question}{Question}

\theoremstyle{remark}

\definecolor{link}{HTML}{135B66}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\A}{\mathbb A}\newcommand{\OO}{\mathcal O}
\DeclareMathOperator{\Br}{Br}\DeclareMathOperator{\Pic}{Pic}

\newcommand{\wh}{\widehat}\newcommand{\SL}{\mathrm{SL}}\newcommand{\PSL}{\mathrm{PSL}}
\DeclareMathOperator{\SO}{SO}\DeclareMathOperator{\Spin}{Spin}
\title[Integral images on smooth quartics]{All enumerable integral images in one genus of smooth quartics}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
Every computably enumerable set over a totally real number ring is a marked integral image of a smooth quartic in one fixed dimension and one adelic genus. The equations can converge profinitely to a quartic with empty or full integral image. Ambient changes of degree at most three identify the models over the finite integral adeles and after inverting three. Every adelic point survives full descent, and inverting any one finite place restores strong approximation. A second construction preserves every integral witness of any affine scheme over all totally real extensions, giving an equivalent quartic form of Matiyasevich's finite-fold conjecture. Polynomial lattices realize arbitrary locally constant prescriptions in a proper spinor genus. At finitely many integer nodes, quadratic Gram matrices suffice for arbitrary Niemeier classes.
\end{abstract}
\maketitle
\tableofcontents

\section{Integral images and local points}
There are two levels of uniformity. A single equation can preserve
every witness, even after passage to every totally real extension.
Alternatively, in fixed dimension, the generic morphism and the
entire model over the finite integral adeles can be held fixed while
the image varies through all enumerable sets. The distinction is
between controlling the points and controlling their projection.

Fix a totally real number field $K$, let $D=\OO_K$, and fix an effective universal
enumeration $E_e$ of the computably enumerable subsets of $D^r$, using an integral basis,
where $r\ge1$. A marked fibre is the scheme obtained by fixing the parameter tuple $t$ in
the projection to $\A^r$. We use strong approximation off a finite set $S$ in its usual
sense of density of rational points in the restricted product of local points outside $S$.
\begin{theorem}\label{th:quartics}
Let $K$ be totally real, $D=\OO_K$, $r\ge1$ and $b\ge1$. For a universal enumeration
$(E_e)_{e\ge0}$ of the computably enumerable subsets of $D^r$ there is an effective
sequence of quartics $Y_e\subset\A_D^N$ for a single $N$, all smooth over $\A_D^r$ by the
same coordinate projection $t$, such that
\[
 t(Y_e(D))=E_e,\qquad
 (Y_e,t)_{D[1/3]}\simeq (Y_*,t)_{D[1/3]},\qquad
 (Y_e,t)_{\wh D}\simeq (Y_*,t)_{\wh D}.
\]
Here $Y_*$ is one fixed smooth quartic, $\wh D=\prod_{v\nmid\infty}\OO_{K_v}$, and the
degree counts every variable including $t$. The displayed isomorphisms extend to
polynomial automorphisms of ambient affine space over the target, of degree at most three
in both directions.
One may prescribe any computable sequence of positive integers $m_e$ and require the
equation of $Y_e$ to be coefficientwise congruent to that of $Y_*$ modulo $m_e$. The
reference quartic can be chosen with empty marked integral image, or with full marked
integral image.
All geometric fibres of $t$ are rational and factorial and the complex fibres are
$b$-connected. On every number-field fibre, including finite extensions, every adelic
point survives full descent and strong approximation off a finite set $S$ holds precisely
when $S$ contains a finite or complex place.
\end{theorem}

\begin{theorem}\label{th:universal}
For any prescribed $b\ge1$ and rational prime $l$, there is one polynomial over $D$ of
degree four in all its variables, including a model parameter $a$ and the target $t$. The
hypersurface is smooth over $D[a,t]$. Its models $Y_e$ at $a=l^e$ have $t(Y_e(D))=E_e$.
They become isomorphic as marked schemes over $D[1/l]$. Their marked point functors are
naturally isomorphic on local $D$-algebras with local maps and on finite $D$-algebras with
all maps.

Their coordinate rings have isomorphic profinite completions. The local comparisons also
respect every inclusion of a discrete valuation ring into its fraction field except those
changing the marking prime $l$ from nonunit to unit.

Every geometric marked fibre is integral, rational and factorial. The complex fibres are
$b$-connected. On every marked characteristic-zero number-field fibre $X/L$, including
after arbitrary finite extensions, $\pi_1^{\mathrm{\acute et}}(X_{\bar L})=1$,
$\Pic(X_{\bar L})=0$ and $\Br(X)=\Br(L)$. All adelic points survive full descent. For
integral target values every marked integral fibre has local integral points at all finite
places, and all reductions of those local points survive descent.
\end{theorem}
\begin{theorem}\label{th:sa}
For each such fibre and each number field $L$ of definition, $X/L$ satisfies strong
approximation off a finite set $S$ of places exactly when $S$ contains a finite or complex
place. Consequently on every integral marked fibre, even one without any global integral
points, one may invert any single finite place and obtain integral points approximating
arbitrarily prescribed local congruences elsewhere. Over every extension having a complex
place, integral points are dense in the product of finite integral local points.
\end{theorem}
\begin{center}\small\begin{tabularx}{\linewidth}{@{}lX@{}}\toprule
Data on the same marked fibres & Consequence\\\midrule
Full descent and all local reductions & Every adelic point survives, for every target.\\
Geometric cohomology in any fixed range & All positive groups in that range can vanish; the integral image still realizes any computably enumerable set.\\
One additional allowed prime denominator & Strong approximation on every fibre, independently of its integral image.\\
Isomorphism over $\widehat\Z$ and over $\Q$ & Any finite list of computably enumerable images occurs (Theorem~\ref{th:genus}).\\\bottomrule\end{tabularx}\end{center}

\section{The quartic}
For a finite list of polynomials $f_j$ of total degree at most two in base variables $x$,
some of which may be marked, put $d_j=2f_j(x)$. For tuples set $Q(w)=\sum w_j^2$ and
$d\cdot w=\sum d_jw_j$. Take $2m\ge8$ auxiliary variables $v$ and put
\[
 T=4u-1,\quad R=1+4s,\quad B=(1+T^2)/2=1-4u+8u^2,\quad
 J=(BR^2-1)/4.
\]
The polynomial $J$ has integral coefficients. Our equation is
\[
 H=Q(d+w)+T^2 Q(w),\qquad H+Q(v)+J=0.                       \tag{1}\label{eq:q}
\]
The variables $u,s,w,v$ are free in every marked fibre. For unrestricted polynomial lists
the degree bound is $\max(4,2\max\deg f_j)$. A rational section over the entire $x$-space
is given by $T=R=0$, $w=-d$, $v_1=1/2$ and all other $v_j=0$. Either of two pure squares
can be chosen to carry the $1/2$.

For $D=\OO_K$ with $K$ totally real, $R$ and $T$ are nonzero algebraic integers and $BR^2$
is a totally positive algebraic integer. The arithmetic--geometric mean inequality gives
\[
 \operatorname{Tr}_{K/\Q}(BR^2)\ \ge\ [K:\Q]N_{K/\Q}(BR^2)^{1/[K:\Q]}
 \ \ge\ [K:\Q].
\]
Every conjugate of every other term in \eqref{eq:q} is a sum of squares. Taking traces
forces $w=v=d=0$ and $BR^2=1$. All conjugates of $B=(1+T^2)/2$ satisfy $B^\sigma\ge
|T^\sigma|$. Since $B$ is a unit, their product gives $1\ge|N(T)|\ge1$. Equality in every
factor forces $T^2=1$. The congruence $T\equiv-1\pmod4$ excludes $+1$, so $u=0$, $B=1$,
and $R^2=1$. The congruence $R\equiv1\pmod4$ gives $s=0$. Conversely each zero of all the
$f_j$ extends uniquely by setting $u=s=w=v=0$. This also applies with fixed target
coordinates.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,every node/.style={font=\small}]

\node (x) at (0,0) {$x:\ f_j(x)=0$};
\node (y) at (6.8,0) {$(x,0,0,0,0)\in Y(\mathcal O_K)$};
\draw[->] (x.north) to[bend left=23] node[above] {adjoin $u=s=w=v=0$} (y.north);
\draw[->] (y.south) to[bend left=23] node[below] {forget the auxiliary coordinates} (x.south);
\end{tikzpicture}
\caption{Over totally real algebraic integers, the trace bound forces every auxiliary coordinate in the quartic to vanish. The two arrows are inverse on integral points and keep every marked coordinate of $x$.}\label{fig:witness}
\end{figure}

For smoothness, work first in characteristic different from two and write $c=1+T^2$. At a
singular point the $w,v$ derivatives give $d=-cw$ and $v=0$, hence $H=T^2cQ(w)$. The
remaining $s,u$ derivatives and eight times \eqref{eq:q} respectively give
\[
       cR=0,\qquad T(8Q(w)+R^2)=0,\qquad 8T^2cQ(w)+cR^2-2=0 .
\]
Subtract $Tc$ times the second expression and $(1-T^2)R$ times the first from the third:
the result is $-2$. This excludes a singular point in every odd characteristic. At two,
\eqref{eq:q} reads $u=Q(v)$ (here $d=0,T=R=1$); the $u$ derivative is a unit. Smoothness
is relative to the entire $x$-space, with flatness also following from monicity in $v_1$.
The characteristic-two fibre is affine space over the base. The polynomial solution for
$u$ lifts uniquely modulo every $2^j$ by its unit derivative, giving compatible
affine-space isomorphisms.

\begin{corollary}\label{cor:scheme}
For every affine finite-type scheme $Z$ over the integers and every $b$ there is a closed
embedding $Z\hookrightarrow Y$ into a smooth affine quartic hypersurface with all the
fibre geometry and the strong approximation criterion above (with empty marking). It
induces a bijection
\[
             Z(\OO_L)\ \xrightarrow{\sim}\ Y(\OO_L)
\]
simultaneously and naturally for every totally real number field $L$. The same holds over
the ring of all totally real algebraic integers. For each number field $L$ and finite set
$S$ of finite places, the induced map on $\OO_{L,S}$-points is a bijection exactly when
$L$ is totally real and $S$ is empty.
\end{corollary}
\begin{proof}
Present the equations of $Z$ by the outputs of an integral multiplication circuit. Its
quadratic gate equations together with the required outputs vanish on a closed graph
isomorphic to $Z$, over every base, including nonreduced test rings. Apply \eqref{eq:q} to
these equations and include the graph by setting $u,s,w,v$ to zero. The trace argument
over each totally real field shows precisely that these are all its integral points, with
the gate coordinates uniquely determined.

A finite tuple in the ring of all totally real algebraic integers lies in the ring of
integers of one finite totally real compositum. The assertion there follows by passage to
the union. If $L$ has a complex place or a denominator is allowed at any finite place,
Theorem~\ref{th:sa} applies off the archimedean places together with $S$. There are
integral local points everywhere and an integral local open away from the embedded $Z$ at
any one odd place outside $S$, by smoothness and positive codimension. Strong
approximation supplies a global $S$-integral point in this open.
\end{proof}

Taking $Z$ empty gives an explicit example, with any even number $2m\ge8$ of $v$ coordinates:
\[
     (2+w)^2+(4u-1)^2w^2+Q(v)
     +\frac{(1-4u+8u^2)(1+4s)^2-1}{4}=0 .
\]
This one smooth quartic has an $\OO_{L,S}$-point exactly when $L$ has a complex place or
$S$ is nonempty. Each of its integral adelic points survives full descent for every $L$.

\section{Geometry of the marked fibres}
Over an algebraically closed field of odd or zero characteristic decompose $Q(v)$ into $m$
hyperbolic planes $\sum b_jc_j$. Write $F=H+J$, so that \eqref{eq:q} is $b\cdot c=-F$. The
polynomial is irreducible, being linear primitive in $c_1$ with coefficient $b_1$ and
remainder not divisible by $b_1$. On the open $b\ne0$ projection to the unused base
variables $(x,u,w,s)$ and $b$ is an affine bundle of rank $m-1$ over the product of affine
space and $\A^m-0$.

The omitted subset has $b=0$ and $F=0$, hence codimension $m$ since $F$ is nonconstant in
$u,s$. This also works after any specialization of the marked coordinates. The open chart
$b_1\ne0$ gives rationality. Removing the omitted subset preserves units and divisor
classes by regularity and codimension at least two. Affine-bundle invariance for the class
group and the same codimension argument on the base give factoriality, while invertible
functions descend on each affine-bundle trivialization and hence are constant.

On complex points the affine bundle over the indicated open is homotopy equivalent to
$S^{2m-1}$. By transverse approximation to a Whitney stratification, maps of disks of
dimension below $2m$ with boundary in that open can be perturbed relative to the boundary
to miss the omitted subset. Hence the whole fibre is $(2m-2)$-connected. Comparison and
the Kummer sequence give trivial geometric \'etale fundamental group and trivial geometric
Brauer group (all Brauer classes are torsion on these smooth affine varieties).

Since the geometric units are constant and geometric Picard group vanishes,
Hochschild--Serre and the rational section give $\Br(X)=\Br(L)$ over each number field.
Every finite \'etale torsor is constant by geometric simple connectivity, and every twist
that has a rational point in its constant factor gives the full ordinary Brauer--Manin
set. Thus every adelic point survives \'etale Brauer--Manin and full descent by
Cao--Demarche--Xu \cite[Thm.~1.5]{CDX}.

At odd places the rational section is integral over integral inputs. At dyadic places
every integral target lifts locally from its affine special fibre by smoothness.

\section{Strong approximation on the individual fibres}
\begin{proof}[Proof of Theorem~\ref{th:sa}]
After any specialization of the marked coordinates, write
$Q(v)=R(y)$, where $y$ collects the other variables and $R=-H-J\ne0$.

\emph{Sufficiency.}
Take a finite or complex $v_0\in S$. It suffices to approximate off
$v_0$, since every omitted factor has a point. Enlarge the places
constrained by the given adelic open to include the remaining
archimedean places, dyadic places and denominators. At each, perturb
within the open to $Q(v)\ne0$. This is possible by smoothness and
geometric integrality. The submersion $Q$ has local sections there,
so a small change of $y$ preserves local solubility in the prescribed
open.

Strong approximation on affine space gives such a rational $y$,
integral elsewhere off $v_0$, with $R(y)\ne0$. At every unconstrained
odd place a hyperbolic plane in the residue form represents $R(y)$
by a nonzero vector, which lifts by Hensel's lemma. At $v_0$ the form
is isotropic by its dimension. The quadric $Q(v)=R(y)$ therefore has
local points everywhere. Strong approximation for this quadric
\cite[Prop.~3.2]{CTX} supplies $v$ with the required local conditions.

\emph{Necessity.}
If $S$ contains only real places, then at every real place
$|v_1|^2\le Q(v)\le-J\le1/4$. Require $|v_1|<1$ at every complex
place and $v_1$ integral at every finite place. The section using
$v_2=1/2$ gives $v_1=0$ even at places of denominators. At one good
finite place perturb to $v_1\ne0$. The resulting adelic open misses
all rational points, since a nonzero algebraic integer cannot have
absolute norm less than one.
\end{proof}

For integral targets, inverting any one prime therefore allows every
finite set of liftable congruences away from that prime. Smoothness
gives surjectivity on every such reduction.

\section{One generic morphism and its integral models}
\begin{proof}[Proof of Theorem~\ref{th:universal}]
Take a quadratic circuit over $D$ in $z,t,x$ defining a projection with image
$\{(l^e,t):t\in E_e\}$. The set of marked pairs is computably enumerable. Its Diophantine
representation follows from the Davis--Putnam--Robinson--Matiyasevich theorem over $\Z$, a
Diophantine definition of $\Z$ in $D$, and integral-basis coordinates \cite{ABHS}.
Introduce a unique output for each arithmetic circuit gate, obtaining the asserted
quadratic system. Keep $z$ as an independent coordinate. Adjoin a scalar row $h-z+a(1+ly)$
and the two coefficient rows of
\[
             (1+lhi)(1+lB)-1 \quad\text{in }D[i],\qquad B=b_0+i b_1 .
\]
Here $i^2=-1$ and taking the coefficients means working in the free quadratic algebra
$D[i]$. All the rows are quadratic including in $a$. Put twice these rows and the circuit
rows into $d$, and use \eqref{eq:q}. At an integral zero the norm identity gives
$(1+l^2h^2)N(1+lB)=1$. The first factor is an algebraic unit whose conjugates are all at
least one. Its norm forces $h=0$, and then $B=0$. Thus $z=a(1+ly)$, and at $a=l^e$
valuations at any place above $l$ force the circuit index to be $e$. Conversely set
$y=h=B=0$ and use an integral witness. This proves the integral image assertion.

After inverting $l$, keep $a(1+ly)$ fixed when changing $a=l^e$ to $a'=l^{e'}$ by an
affine change of $y$. In a local ring where $l$ is a nonunit keep $z,t,x,y$ fixed, put
$h'=h+(a-a')(1+ly)$ and
\[
          B'=B+(h-h')i(1+lh'i)^{-1}(1+lB).
\]
This change preserves the two complex coefficient rows because
$(1+lh'i)(1+lB')=(1+lhi)(1+lB)$. Its denominator has norm $1+l^2h'^2$, a unit. The inverse
is obtained by interchanging the parameters. It also fixes the scalar row, so the entire
quartic is unchanged. Both formulas are compatible with local homomorphisms in their
respective sectors, and with the indicated generic-point maps because both endpoints there
use the same formula. On a finite ring decompose into its local factors. These comparisons
give natural isomorphisms on finite rings with arbitrary homomorphisms, hence isomorphic
profinite completions.
\end{proof}

\begin{theorem}\label{th:genus}
Over the integers $D$ of a totally real number field $K$, consider any finite list of
affine finite-type schemes $Z_1,\ldots,Z_n$ with chosen morphisms $Z_j\to\A^r_D$. They
admit closed embeddings $Z_a\hookrightarrow Y_a$ over $\A^r_D$ into smooth quartics that
are mutually isomorphic over $\widehat D$ and over $K$, as schemes over the marked target.
For every totally real finite extension $L/K$ the immersion induces a bijection
$Z_a(\OO_L)\to Y_a(\OO_L)$, preserving each individual fibre and its number of witnesses.

All the high-connectivity, descent and strong approximation conclusions hold as above.
Consequently any finite list of enumerable subsets of $D^r$ occurs as the marked integral
images. In particular a fixed pair of quartics can have the halting set and the empty set
as their integral images, despite scheme-isomorphic marked fibres over every $\Z_p$ and
over $\Q$.
\end{theorem}
\begin{proof}
Use $q_+(x,y)=x^2+14y^2$ and $q_-(x,y)=2x^2+7y^2$. Only $q_+$ represents one over a
totally real number ring: for $q_-$ every real conjugate of both variables has absolute
value less than one, contradicting the norm for a nonzero variable. For $q_+=1$ the same
argument kills $y$, leaving $x=\pm1$. The forms are isometric over $\Q$ and over $\Z_p$
away from three by $M:(x,y)\mapsto(2x-7y,x+y)/3$ from $q_-$ to $q_+$. At three take
$(x,y)\mapsto(\sqrt7\,y,x/\sqrt7)$ with the unit square root in $\Z_3$.

Use idempotent variables $e_j$ with $\sum_j e_j=1$ and one two-vector $X_j$ for each
label. In model $a$ use the plus form in block $a$ and the minus form in all other blocks.
Set $r_+=(1,0)$ and $r_-=(-1,1)$. For the appropriate sign impose the quadratic row
\[
                     q_{\pm}(r_\pm e_j+4X_j)-e_j=0 .
\]
At an integral point exactly one $e_j=1$. All inactive $X_j$ vanish by total positivity.
The active sign must be plus; the required value $x\equiv1\pmod4$ excludes $-1$, so the
unique solution in the active vector is $X_a=0$. At each of the above local isometries $U$
the coordinate change
\[
               X'_j=U X_j+\frac{U r_- -r_+}{4}\,e_j
\]
compares the two rows identically as polynomials. It is integral at two since $M
r_-=(-3,0)$. Elsewhere $4$ is invertible. The local affine linear changes and their
inverses assemble over $\widehat\Z$, hence over $\widehat D$.

For each $Z_j$ use an affine presentation of its graph over the common variables $t$.
Impose each defining equation when $e_j=1$, and pin each of its private original variables
to zero when $e_j=0$, using $(1-e_j)x=0$. To keep degree two, evaluate every defining
polynomial by its own multiplication circuit regardless of $e_j$, then multiply its affine
output by $e_j$. All gate coordinates are determined uniquely, even on the inactive blocks.

None involves $X_j$. The integral zero set therefore consists precisely of the graph of
$Z_a$ with its unique extra coordinates, over every totally real $\OO_L$. This graph is a
closed copy of $Z_a$ over the integral base. Applying \eqref{eq:q} gives the desired
embeddings. Because every single row is preserved by the displayed affine changes, the
quartics themselves are isomorphic locally and rationally over the marked target.
\end{proof}

For instance, let $Z_j=\operatorname{Spec}\OO_{F_j}$ for any finite list of totally real
fields over $\Q$. The number of integral points of the $j$th quartic over $\OO_L$ is
precisely the number of field embeddings $F_j\hookrightarrow L$ for every totally real
$L$. Over every $L$ with a complex place all the quartics instead have dense integral
points in the full product of finite local integral points.

\paragraph{Computational and degree consequences.}
For fixed $b,r$ and a totally real $K$, the ambient dimension for
Theorem~\ref{th:universal} is fixed once the universal enumeration is chosen. Integral
solubility for smooth quartic hypersurfaces with the indicated connectivity, local points
and trivial geometric Brauer group is computably enumerable complete under many-one
reductions, already over $\Z$; specialize the target of the model representing the halting
set.

In the universal enumeration, asking whether full descent suffices for integral solubility
on every marked integral fibre is $\Pi^0_2$-complete, since this holds precisely when
$E_e=D^r$. Indeed to reduce $\forall n\,\exists m\,R(i,n,m)$ enumerate the $n$th target
when its required witness for $i$ is found. All these statements on one equation use
degree four. A coordinate-image analogue for unrestricted cubic equations over $\Z$ would
imply undecidability of cubic integral solubility.

\begin{corollary}\label{cor:finitefold}
Every integral Diophantine representation over $\Z$ admits a single smooth quartic
representation preserving the number of witnesses at \emph{each} parameter. In particular
Matiyasevich's finite-fold conjecture \cite{Mat} is equivalent to its assertion for these
quartics, even with arbitrarily high connectivity and the stated strong approximation
criterion. Integral solubility is undecidable on this class. Even under the promise that a
quartic has one or infinitely many integral points, deciding which occurs is undecidable.
\end{corollary}
\begin{proof}
Use the unique gate lifts and the unique point extension from Corollary~\ref{cor:scheme},
leaving the target variables as coordinates. For the customary formulation over the
natural numbers, reduce nonnegativity to four integer squares; every fixed nonnegative
integer has finitely many such representations. Conversely each integer can be encoded
uniquely as $a-b$ with $a,b\ge0$ and $ab=0$. Thus the finite-fold property transfers
between conventions.

No assertion that arbitrary enumerable sets have finite-fold representations is needed.
For the promise, start with the disjoint union of one point and $Z\times\A^1$ for the
input Diophantine scheme $Z$. Its integral point set is a singleton if $Z(\Z)$ is empty
and infinite otherwise. Apply Corollary~\ref{cor:scheme}.
\end{proof}

The familiar reduction of Hilbert's tenth problem to degree four uses sums of squares of
quadratic circuit equations. Poonen's Lemma 4.1 uses $f^2+c(y^2-y)$ and Bertini to achieve
smoothness over $\Q$. His Corollary 4.3 proves undecidability under a smooth
projective-closure condition for systems of equations \cite{Poonen}; the compactifications
of the present affine quartics need not satisfy that condition. The substantive additional
conclusions here are integral smoothness of the single equation, high connectivity, the
exact omitted-place criterion and the comparison of marked models.

\section{One genus in fixed dimension}
The remaining task in Theorem~\ref{th:quartics} is to realize all
images in a single dimension with a common adelic model. The size of
the coefficients may increase.

The Davis--Putnam--Robinson--Matiyasevich theorem represents enumerable sets
by integral polynomial witnesses. Over $\Z$, Poonen also obtains undecidability
for systems with smooth, geometrically integral projective closure over $\Q$
\cite[Cor.~4.3]{Poonen}. Here the geometry being fixed is the marked generic
fibre and the entire marked integral model at each finite place. We use
\emph{one genus} in this sense throughout.
Let $L/K$ be finite and let $D_{L,w}$ denote the elements integral
outside a finite place $w$. Then
\begin{equation}\label{eq:one-place}
 t\bigl(Y_e(D_{L,w})\bigr)=D_{L,w}^{\,r}\qquad\text{for every }e .
\end{equation}
Indeed, the local sections on each fibre give a nonempty adelic
open of points integral away from $w$. Strong approximation meets
this open even after prescribing finitely many nonempty local opens.

\begin{center}\small\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.28\linewidth}>{\raggedright\arraybackslash}X@{}}\toprule
Mathematical input & Conclusion and proof\\\midrule
A square-zero endomorphism in a local isometry group
 & A quadratic Gram matrix prescribes either of two quaternary lattice classes at every chosen integer node. \hyperref[th:pencil]{Theorem~\ref*{th:pencil}}.\\
A positive definite proper spinor genus
 & Each prescribed node may carry a different Niemeier lattice, still with a quadratic Gram matrix. \hyperref[cor:niemeier]{Corollary~\ref*{cor:niemeier}}.\\
A norm-one vector in a fixed residue class
 & The vector selects one row of a universal Diophantine relation. The \hyperref[eq:quartic]{quartic equation} preserves its integral witnesses.\\
A prescribed coefficient neighbourhood & Every enumerable image occurs arbitrarily late. Every nontrivial property of that image is undecidable (\hyperref[cor:rice]{Corollary~\ref*{cor:rice}}).\\
All local integral fibres have points surviving descent
 & Sufficiency of descent on every integral target fibre is $\Pi^0_2$-complete. \hyperref[cor:complexity]{Corollary~\ref*{cor:complexity}}.\\\bottomrule
\end{tabularx}\end{center}
The inverse of $I+zN$ is $I-zN$ when $N^2=0$. The transformed
Gram matrix is therefore quadratic in $z$ and its norm quartic in
$(z,V)$. We interpolate lattice classes and insert the norm directly.

\par\Needspace{8\baselineskip}
\begin{question}[A single cubic in a fixed genus]\label{q:cubic}
Can all computably enumerable subsets of $\mathbb Z$ occur as
$t(Y(\mathbb Z))$ for hypersurfaces $Y\subset\mathbb A^m_{\mathbb Z}$
of total degree three, with $m$ fixed and $t$ a coordinate,
such that $Y\to\mathbb A^1_{\mathbb Z}$ is smooth with geometrically
integral rational fibres and the marked models are all isomorphic
over $\widehat{\mathbb Z}$? Such a family would put undecidability
of integral solvability inside one smooth cubic genus.
\end{question}

\section{Simultaneous local translates}
\begin{lemma}\label{lem:dynamics}
Let $H$ be the central quotient of the rational points of an isotropic, simply connected,
absolutely almost simple group over $\Q_p$, and let $\Gamma$ be a uniform arithmetic
lattice in $H$. If the lattices $g_i^{-1}\Gamma g_i$ are pairwise incommensurable, then
\[
 \{(\Gamma g_1h,\ldots,\Gamma g_mh):h\in H\}
 \quad\text{is dense in } (\Gamma\backslash H)^m.
\]
For any nontrivial one-parameter unipotent $u$ and any distinct rational numbers $a_i$,
one may take $g_i=u(\lambda a_i)$ for a suitable $\lambda\in\Q_p$.
\end{lemma}
\begin{proof}
The local generation theorem and the Tits simplicity theorem give generation by the
one-parameter unipotents and abstract simplicity modulo the centre \cite[Ch.~7]{PR}. Apply
Ratner's $p$-adic orbit-closure theorem \cite{Rat} to the action of the diagonal copy of
$H$. Its orbit closure is a homogeneous orbit of a closed subgroup $S$ containing the
diagonal, with finite invariant volume. Equivalently one can apply that theorem before
passing to the finite central quotient, then project.

Every subgroup of $H^m$ containing the diagonal is a product of diagonals on blocks of a
partition. Induct on $m$: after projecting away the last factor, the kernel inside that
factor is normal in $H$. If it is $H$, the last factor is free. Otherwise one has the
graph of a surjection from the preceding product of simple groups onto $H$. Its mutually
commuting normal factor images force exactly one nontrivial factor, and containing the
diagonal makes the induced automorphism the identity.

In the homogeneous orbit the stabilizer for each block is the intersection of its
conjugate lattices. The product of these stabilizers has finite covolume. Each block
intersection hence has finite index in each constituent lattice. The hypothesis forces
every block to be a singleton.

For the last assertion the commensurator of $\Gamma$ is countable. A uniform lattice in
the compactly generated $p$-adic group $H$ is finitely generated. There are countably many
isomorphisms between its finite-index subgroups, and a given one is induced by at most one
conjugation in $H$: the centralizer of a finite-index lattice is central by Borel density
and the centre of $H$ is trivial. Exclude the countably many $\lambda$ such that
$u(\lambda(a_i-a_j))$ commensurates $\Gamma$. The lemma follows.
\end{proof}
\section{Quadratic Gram matrices at arbitrary nodes}
Set $q_+(x)=x_1^2+14x_2^2+x_3^2+14x_4^2$ and $q_-(x)=2x_1^2+7x_2^2+2x_3^2+7x_4^2$. Let
$r_0$ be the first coordinate vector.
\begin{theorem}\label{th:pencil}
At any finite set of distinct integer nodes prescribe either $q_+$ or $q_-$. There is an
effectively obtainable polynomial lattice $q_z(V)$ on $\Z[z]^4$ with Gram coefficients of
degree at most two, isometric to $q_+$ over $\Z[1/3][z]$ and $\wh\Z[z]$, taking the
prescribed integral isometry classes. At every plus node its unique norm-one vector
congruent to $r_0$ modulo four over any totally real number ring is integral over $\Z$. At
every minus node no such ring has a norm-one vector. One can choose $q_z\equiv
q_+\pmod{8}$ coefficientwise.
\end{theorem}
\begin{proof}
Use the definite quaternion algebra $B=(-14,-1)_\Q$, with coordinate norm $q_+$ on the
order $L$ generated over $\Z$ by $1,i,j,ij$ for $i^2=-14,j^2=-1,ji=-ij$. At three choose
$\beta\in\Z_3$, $\beta^2=-14$, $\beta\equiv1\bmod3$. Under the splitting into two-by-two
matrices the entries are
\[
 \begin{pmatrix}r_1&r_2\\-s_2&s_1\end{pmatrix},\qquad
 r_k=x_{2k-1}+\beta x_{2k},\quad s_k=x_{2k-1}-\beta x_{2k}.
\]
The local group $\SL_2(\Q_3)$ acts by left multiplication, preserving the norm. Put
$H=\PSL_2(\Q_3)$ and let $\Gamma$ be the image of the rational norm-one elements
preserving $L$ away from three and congruent to $I$ modulo eight there. This arithmetic
lattice is uniform since $B$ is definite \cite[Ch.~5]{PR}. Let $C$ be the local stabilizer
of $L_3$ in $H$. Put $h_-=\operatorname{diag}(3,1/3)$ and $h_+=1$. At three $h_-
L_3=(M\oplus M)L_3$ for
\[
 M=\frac13\begin{pmatrix}2&-7\\1&1\end{pmatrix}.
\]
Indeed in each binary block $r$ is scaled by three and $s$ by one third. Both columns of
$M$ have $r$-coordinate in $3\Z_3$ because $v_3(2+\beta)=v_3(-7+\beta)=2$, and
$s$-coordinates in $3^{-1}\Z_3$. Equality follows by the determinants. Away from three $M$
is integral unimodular, and $M^t\operatorname{diag}(1,14)M=\operatorname{diag}(2,7)$.

Write $u(z)=\left(\begin{smallmatrix}1&z\\0&1\end{smallmatrix}\right)$. Lemma~\ref{lem:dynamics} gives $h\in\SL_2(\Q_3)$ with $G(a_j)L_3=\gamma_j h_{\pm}L_3$ for $G(z)=u(\lambda z)h$ and suitable rational representatives $\gamma_j$ of the lattice; central signs preserve $L_3$. In this quaternion case even $\lambda=1$ works: a commensurator conjugates to itself the rational linear span of lifts of a finite-index arithmetic subgroup, namely $B$ by Zariski density in $\SL_2$ and the matrix splitting. By Skolem--Noether it is projectively represented by a rational quaternion. A rational quaternion with repeated eigenvalue is scalar because $B$ is a division algebra, so the projective commensurator contains no nontrivial unipotents.

In the four-dimensional representation $G(z)=(I+zN)h$ with $N^2=0$. Choose
$B(z)=(I+zN')h'$ over $\Z[1/3]$ arbitrarily close coefficientwise at three, with
$(N')^2=0$, $N'\equiv0\bmod8$ and $h'\equiv I\bmod8$, $\det h'=1$. Here and below a matrix
symbol for $h$ denotes its linear representation. To justify approximation, put $N$ in its
square-zero Jordan form by a constant change of basis. Factor that change of basis as a
special linear matrix times a diagonal; the latter merely rescales the disjoint elementary
Jordan entries.

Approximate the special linear matrix and its inverse by a product of elementary matrices
over $\Z[1/3]$, and approximate the rescaled entries in $8\Z[1/3]$. Approximate the
elementary factors of $h$ by factors congruent to the identity modulo eight. Density at
three in each prescribed residue class away from three proves the claim.

Arrange that $C(z)=G(z)^{-1}B(z)$ is integral coefficientwise at three, hence invertible
integrally by determinant one. This requires only a fixed finite approximation because
$G^{-1}$ is polynomial. Put $q_z=q_+(B(z)V)$. Its coefficients are integral, lying both in
$\Z_3$ and in $\Z[1/3]$, since it equals $q_+(C(z)V)$ at three. The two comparison
matrices $B,C$ and their inverses have degrees at most one and two respectively in $z$.
For $C^{-1}$ use $B^{-1}G$. These comparisons assemble over $\wh\Z[z]$. The two local
descriptions of the form are displayed in Figure~\ref{fig:chart}.
\begin{figure}[htb]\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\node (s) at (0,0) {$(\Q_3[z]^4,q_z)$};
\node (up) at (7.7,1.05) {$(\Q_3[z]^4,q_+)$};
\node (down) at (7.7,-1.05) {$(\Q_3[z]^4,q_+)$};
\draw[->,thick,teal!75!black] (s) -- node[midway,sloped,above] {$B(z)$ over $\Z[1/3][z]$} (up);
\draw[->,thick,dashed] (s) -- node[midway,sloped,below] {$C(z)$ over $\Z_3[z]$} (down);
\draw[->] (down) -- node[right] {$G(z)$} (up);
\end{tikzpicture}
\caption{The coordinate changes agree by $B=GC$. The right-hand map preserves $q_+$ over $\Q_3[z]$. Thus the Gram coefficients of $q_z$ belong to both $\Z[1/3][z]$ and $\Z_3[z]$ and hence to $\Z[z]$. The matrices $G(a_j)$ control the integral classes at the chosen nodes.}
\label{fig:chart}
\end{figure}
At a prescribed node, $B(a_j)L$ and $\gamma_jL$ or $\gamma_j(M\oplus M)L$ have the same
local components everywhere and hence agree globally. At a plus node $B(a_j)^{-1}\gamma_j$
is unimodular and congruent to the identity modulo four. Over a totally real number ring
each nonzero coordinate of a norm-one vector for $q_+$ has absolute value at most one at
all conjugates, forcing a unit of absolute value one everywhere, hence $\pm1$. Only $\pm
e_1,\pm e_3$ occur. The residue selects $e_1$. For $q_-$ every coordinate would have
absolute value strictly below one at every conjugate, forcing all coordinates to vanish.

The construction is effective without an effective orbit-closure bound. In the indicated
matrix splitting the local coordinates have coefficients in $\Q(\beta)\subset\Q_3$.
Enumerate rational determinant-one matrices $h$ in split coordinates and rational
quaternionic $\gamma_j$ of norm one, satisfying the integral conditions away from three.
Test $G(a_j)L_3=\gamma_jh_{\pm}L_3$ by finite valuation tests of matrix entries and
inverses in $\Q(\beta)$. The target conditions are open and $\SL_2(\Q)$ is locally dense,
so the enumeration terminates. The subsequent coefficient approximations have computable
precision bounds.
\end{proof}

\smallskip\noindent\emph{A quadratic pencil with two integral minima.} For an explicit nonconstant example take $D_0=\operatorname{diag}(1,14,1,14)$ and
\[
 A=-\tfrac{16}{3}\begin{pmatrix}-2&-4\\1&2\end{pmatrix},\qquad
 N=\begin{pmatrix}0&-A\\ A&0\end{pmatrix},\qquad
 D(z)=(I+zN)^tD_0(I+zN).
\]
Here $N^2=0$, $D(z)\in\operatorname{Mat}_4(\Z[z])$ and $D(z)\equiv D_0\bmod8$. The
integral isometry class is periodic modulo three because $3N$ is integral. Its minimum is
one on $3\Z$ and three elsewhere. To check the latter assertion it suffices at $z=\pm1$ to
enumerate integral numerators of norm $9,18,27$ for $D_0$ and retain the $v$ for which
$(I-zN)v/3$ is integral. The following table gives the count in both nonzero residue
classes and in the reference class. Its last three columns count vectors, including each
sign.
\begin{center}\small\begin{tabular}{@{}ccrrr@{}}\toprule
$z\bmod3$ & Minimum & Norm $1$ & Norm $2$ & Norm $3$\\\midrule
$0$ & $1$ & $4$ & $4$ & $0$\\
$1,-1$ & $3$ & $0$ & $0$ & $4$\\\bottomrule
\end{tabular}\end{center}
For $z=0$ these entries follow directly from $D_0$. For $z=\pm1$ the numerator test just given is finite since $D_0$ is positive definite. At any other integer use $I+3N\in\mathrm{SL}_4(\Z)$ to transport the count. The local comparison at three also follows directly: use $G(z)=u(z/3)$ in the quaternion splitting. Its linear coefficient has the displayed block shape with $A=(6\beta)^{-1}\left(\begin{smallmatrix}\beta&-\beta^2\\1&-\beta\end{smallmatrix}\right)$. Since $\beta\equiv-2\bmod9$ and $(2\beta)^{-1}\equiv-16\bmod9$, the linear coefficients of $G$ and $I+zN$ differ by a multiple of three. Multiplication by $G^{-1}$ leaves integral polynomial coefficients.

\begin{corollary}\label{cor:niemeier}
Let $p$ be any prime and prescribe, independently at any finite set of distinct integers,
any of the 24 Niemeier lattices. One even unimodular polynomial lattice over $\Z[z]$
realizes the prescription, is constant up to integral isometry over $\Z[1/p][z]$ and
$\wh\Z[z]$, and has Gram matrix of degree at most two. The same holds for assignments in a
single proper spinor genus of a positive definite integral lattice of rank at least five
when its rational space has Witt index at least two over $\Q_p$. Degree two in the Gram
matrix is sharp for assignments containing different isometry classes under positivity at
every real specialization.
\end{corollary}
\begin{proof}
Let $V$ be the rational quadratic space and use $H=\operatorname{Spin}(V)(\Q_p)/Z$ with
$Z$ its centre. The centre acts trivially or by a scalar sign on the vector representation
and hence preserves every local lattice. Strong approximation for the isotropic simply
connected spin group away from $p$ and infinity gives representatives of all assigned
classes differing from the reference lattice only at $p$, there by some $h_i$ in the local
spin image.

Indeed in the adelic description of a proper spinor genus choose a rational spin element
that brings the local lattices at every other prime into their reference stabilizers. The
subgroup of rational rotations lifting from spin elements and preserving the reference
lattice away from $p$ is obtained from a uniform arithmetic lattice in the local spin
group, since $V$ is positive definite. Apply Lemma~\ref{lem:dynamics} with this lattice
and the open cosets of the local lattice stabilizers at the $h_i$.

For independent orthogonal isotropic $a,b$ over $\Q_p$, put
$Nx=(x,a)b-(x,b)a$. Then $N$ is skew and $N^2=0$. The root group
$I+sN$ lifts to the spin group. Apply the approximation and lattice
intersection of Theorem~\ref{th:pencil} to $(I+\lambda zN)h$ at
$p$ alone. Applying it to the half-norm preserves evenness.

The 24 Niemeier lattices lie in one genus \cite{CS}. At each finite
place the local $u$-invariant is four, so the Witt index is at least
ten. Choose a primitive isotropic $e$ and $(e,f)=1$ by unimodularity.
Evenness makes $f-(f,f)e/2$ an integral isotropic partner even at two.
Interchanging the partners corrects the determinant, and the rotations
$\operatorname{diag}(a,a^{-1})$ realize every unit spinor norm.

By Hasse--Minkowski the rational space represents every positive
rational number. Products of reflections thus realize all positive
rational spinor norms. One such product removes the valuation parities
of an adelic proper comparison. Integral rotations remove the remaining
unit classes, so the comparison lifts to spin and the proper spinor
genus is unique. Finally positivity of $A+zB$ for all real $z$ forces
$x^t Bx=0$ for every $x$, hence $B=0$.
\end{proof}
\section{One genus and all enumerable images}
\begin{lemma}\label{lem:codes}
There are computable distinct positive integers $a_e$ and polynomial forms $q_e(z,V)$ as
in Theorem~\ref{th:pencil} such that the specialization at $a_i$ has the minus class
whenever $i\ne e$ and has the marked plus class when $i=e$.
\end{lemma}
\begin{proof}
At stage $e$ choose a new positive integer sufficiently close to zero at three that all
previously chosen forms have their negative class there. This is possible because each has
that class at zero and the local lattice coset is constant on a neighbourhood of zero.
Indeed away from three the rational comparison matrices are unimodular at every integral
argument. At three a sufficiently close local matrix gives the identical local lattice, so
intersection gives the same global class.

Effectively choose $a_e$ by enumerating integers and isometries of their forms to the
negative model, dovetailing; one may impose $3^e\mid a_e$. Apply Theorem~\ref{th:pencil}
with minus at all earlier nodes and zero, and plus at $a_e$. The induction proves the
lemma.
\end{proof}
At the integer nodes the norm-one condition has incidence matrix
\[
 \mathbf{1}\{\exists V\equiv r_0\pmod4:\ q_e(a_i,V)=1\}=\delta_{ei}.
\]
At a diagonal entry the vector is unique. It remains to force the auxiliary
variables to satisfy both this norm condition and the Diophantine equations
using one smooth quartic.
\begin{proof}[Proof of Theorem~\ref{th:quartics}]
\emph{The equation.}
Choose one affine presentation $P(z,t,x)=0$ on $D$ whose marked image in $(z,t)$ is
exactly the enumerable set of pairs $(a_i,t)$ with $t\in E_i$. The integral version of the
Davis--Putnam--Robinson--Matiyasevich theorem gives it over $\Z$. The Diophantine
definition of $\Z$ over $D$ gives it over a number ring by expressing all coordinates in
an integral basis \cite{ABHS}. Quadratic multiplication gates express $P=0$ by a finite
fixed list of quadratics $f_j$; on the zero locus gate outputs are uniquely determined.
Put $d=(2f_j)_j$, $Q(w)=\sum w_j^2$, and introduce $2m\ge8$ additional coordinates $v$.
Write
\[
 T=4u-1,\quad R=1+4s,\quad c=1+T^2,\quad J=((c/2)R^2-1)/4.
\]
The desired equation, including its distinguished quartic $q_*$ obtained by taking the
constant lattice $q_+$, is
\[
 Q(d+w)+T^2 Q(w)+Q(v)+J+\frac{q_e(z,r_0+4X)-1}{4}=0.
 \tag{2}\label{eq:quartic}
\]
Its last numerator is divisible by four coefficientwise and every term has degree at most
four. A nonzero quartic monomial in $u,s$ makes the degree four. For the isomorphisms to
the reference use the ambient change $X\mapsto(A(z)(r_0+4X)-r_0)/4$, where $A=B$ over
$D[1/3]$ and $A=C$ at three. Both directions are integral away from three by the
congruence at two, and at three four is a unit. The degree of each polynomial change over
$\wh D$ is at most three, since both comparison matrices and their inverses have degrees
at most two. The base variables, including the marking and gates, are fixed.

For an integral solution over a totally real number ring, the conjugates of all the
indicated polynomial norms are positive definite on nonzero vectors because of the
rational isometries $B(z)$. Write $V=r_0+4X$. Both $V$ and $TR$ are nonzero by their
residues. Thus the totally positive algebraic integers $q_e(z,V)$ and $(c/2)R^2$ each have
trace at least the field degree by the norm and arithmetic--geometric mean inequality.
Indeed, four times \eqref{eq:quartic} gives the trace identity
\[
\begin{split}
0={}&4\operatorname{Tr}_{K/\Q}\!\left(Q(d+w)+T^2Q(w)+Q(v)\right)\\
 &+\big[\operatorname{Tr}_{K/\Q}((c/2)R^2)-[K:\Q]\big]
  +\big[\operatorname{Tr}_{K/\Q}(q_e(z,V))-[K:\Q]\big].
\end{split}
\]
All three terms are nonnegative. Equality forces $w=d=v=0$ and both algebraic integers to
equal one by equality in the arithmetic--geometric mean inequality. For $(c/2)R^2=1$ use
$c/2\ge|T|$ at each real place: $c/2$ is a unit, so the norm of $T$ forces equality
everywhere and $T^2=1$. The residues of $T,R$ modulo four now force $u=s=0$. Over $D$ the
equations $d=0$ select precisely the coded parameters $(a_i,t)$, and the shifted lattice
row selects $i=e$ with one vector.

Thus projection identifies the full set of witnesses, for the chosen affine presentation
at $a_e$, with that of the marked quartic over $D$. This proves the integral assertion.
The count here is relative to the chosen representation of the enumerable relation.

\smallskip\noindent\emph{Prescribed congruences and the reference image.} To arrange the coefficient congruences, in model $e$ impose $B\equiv I$ modulo the part of $8m_e$ prime to three in $\Z[1/3][z]$ and approximate $G$ closely enough that $C=G^{-1}B\equiv I$ modulo the three-primary part of $8m_e$ in $\Z_3[z]$. The elementary approximations in the proof of Theorem~\ref{th:pencil} permit both conditions simultaneously. Consequently the Gram coefficients agree with the reference modulo $8m_e$, and \eqref{eq:quartic} agrees modulo $m_e$. These refinements preserve the prescribed lattice classes. For $m_e=e!$ the coefficient vectors converge to the reference in the profinite topology while the images still enumerate all $E_e$.

For the constant plus reference the image is $D^r$, since the union of all sets in a
universal enumeration is the full target. To get an empty reference use instead the base
lattice $L'=(M\oplus M)L$, express all matrices in this lattice basis, and set
$r_0'=(-1,1,0,0)$, of norm nine for the reference form $q_-$. At three $L'_3=h_-L_3$, so
$h_-^{-1}$ gives the plus target and the identity the minus target.

Away from three the two underlying lattices agree; the marked residue is correct because
$(M\oplus M)r'_0=-3e_1\equiv e_1\bmod4$. At every plus node the same residue argument
therefore selects exactly one integral root. The constant minus reference has no norm-one
vector, hence has empty integral image. Its shifted norm numerator is integral after
division by four, since nine is one modulo four. The isometries and degree bounds hold
with this new reference.

The section over the field uses the rational norm-one vector $(M\oplus M)^{-1}e_1$. At
three the form $q_-$ has an integral norm-one vector $(0,1/\sqrt7,0,0)$, and four is a
unit; elsewhere the preceding section and the dyadic lifting argument apply.

\smallskip\noindent\emph{Smoothness and local sections.} For smoothness over the full base of non-auxiliary coordinates of $P$ (in particular over $t$), in odd characteristic the $X$-derivatives at a singular point give $q_e(z,V)=0$ by Euler's identity, also when the reduced Gram matrix degenerates. The $w,v$ derivatives give $d=-cw$, $v=0$. From the $s,u$ derivatives and eight times \eqref{eq:quartic} obtain
\[
 cR=0,\qquad T\big(8Q(w)+R^2\big)=0,\qquad
 8T^2cQ(w)+cR^2-4=0.
\]
Subtract $Tc$ times the middle expression and $(1-T^2)R$ times the first from the third.
The result $-4$ gives a contradiction. In characteristic two the additional norm term is
independent of $u$ and the $u$-derivative of the original equation equals one. Flatness
follows also by monicity in $v_1$. This proves smoothness and gives integral local points
at dyadic places by lifting solutions of the affine special fibre, where $u$ occurs
linearly. At odd places the plus reference section has $r_0+4X=r_0$, $T=R=0$, $w=-d$,
$v_1=1/2$, $v_j=0$ for $j>1$; over the finite valuation rings use the model comparisons
(at three, the other denominators are units).

\smallskip\noindent\emph{Geometric fibres and descent.}\hypertarget{proof:fibre-descent}{}
In characteristic two the fibre is affine space. Otherwise split $Q(v)$
geometrically as $b\cdot c$ with $b,c$ of length $m$. The equation
is primitive and linear in $c_1$. The open $b\ne0$ is an affine bundle
over affine space times $\A^m-0$, and its complement has codimension
$m$ since the residual equation is nonconstant in $u,s$. This proves
integrality and rationality, and gives constant units and trivial
class group by excision. Over $\mathbb C$ the open retracts up to
homotopy onto $S^{2m-1}$. Transversality to a Whitney stratification
of the complement gives $(2m-2)$-connectedness of the fibre.
Choose $m$ accordingly.

For a fibre $X$ over a number field $L$, comparison and the Kummer
sequence give
\[
 H^2_{\mathrm{\acute et}}(X_{\overline L},\mu_n)=0
 \quad\Longrightarrow\quad \mathrm{Br}(X_{\overline L})[n]=0
 \qquad(n\ge2).
\]
The geometric Brauer group is torsion. Hochschild--Serre, the units
and Picard calculations and the section give
$\mathrm{Br}(L)\simeq\mathrm{Br}(X)$. Geometric simple connectivity
makes every finite étale torsor a pullback from the field, hence split
after twisting. Every adelic point survives étale Brauer--Manin and
thus full descent \cite[Th.~1.5]{CDX}.

\smallskip\noindent\emph{Strong approximation.}
Write $Q(v)=H(y)$ in the remaining coordinates. Omit a finite or
complex place $v_0$. Include all other archimedean, bad and dyadic
places among the constrained opens. Perturb there to $Q(v)\ne0$ by
smoothness and geometric integrality. Local sections of $Q$ allow
small variations of $y$. Approximate $y$ by a rational tuple integral
elsewhere off $v_0$ and with $H(y)\ne0$. At every other good odd
place a nonzero solution on a residue hyperbolic plane lifts by
Hensel's lemma. Isotropy gives a solution at $v_0$. Strong approximation
on the quadric \cite[Prop.~3.2]{CTX} now supplies $v$.

If every omitted place is real, the two shifted terms in
\eqref{eq:quartic} are each at least $-1/4$ at real places, so
$|v_1|^2\le1/2$. Require $|v_1|<1$ at complex places and integrality
of $v_1$ at finite places. Use the section on the second square and
dyadic lifting, allowing denominators in the other coordinates where
necessary. At one good finite place perturb to $v_1\ne0$. A rational
point in this open would give a nonzero algebraic integer of absolute
norm less than one.
\end{proof}

\begin{corollary}\label{cor:complexity}
For fixed $D,r,b$ in Theorem~\ref{th:quartics}, equality of the marked integral images of
two members of the effective sequence is $\Pi^0_2$-complete for a standard acceptable
enumeration. The same is true of the condition that full descent suffices for integral
solubility on every integral marked fibre of one member. Existence of an integral point on
a marked fibre is computably enumerable complete as the model and target vary.
\end{corollary}
\begin{proof}
All integral target fibres have local integral points surviving descent. Hence sufficiency
on every fibre is precisely $E_e=D^r$, the totality index set. Equality of enumerable sets
has the same complexity, already against an index for the full target. The usual universal
membership reduction gives the last assertion. These lower bounds persist when the
rational ambient comparison and its inverse are part of the input, because the
construction computes the comparison, and when any prescribed computable coefficient
precision relative to the fixed empty reference is imposed.
\end{proof}

\begin{corollary}\label{cor:rice}
Fix the empty or the full reference in Theorem~\ref{th:quartics}. There is a single
effective sequence $Y_e\to Y_*$ coefficientwise for the profinite topology such that every
congruence neighbourhood of $Y_*$ contains, arbitrarily far along the sequence, a member
for each computably enumerable subset of $D^r$. Let $\mathcal P$ be any property of
subsets of $D^r$ that holds for some computably enumerable set and fails for another. In
every such neighbourhood there is no algorithm deciding from the quartic equation whether
its marked integral image has $\mathcal P$, even with the computed ambient comparison over
$D[1/3]$ and its inverse.
\end{corollary}
\begin{proof}
Take an acceptable enumeration of the computably enumerable sets and require the
coefficients at index $e$ to agree with the reference modulo $e!$. For any fixed
neighbourhood it suffices to work modulo a positive integer $m$: every nonzero ideal of
$D$ contains such an integer. Effective padding gives, for any index $i$ and bound $s$,
another index $e>\max(m,s)$ with $E_e=E_i$. Concretely, an enumerating program can contain
arbitrarily many unused instructions, and the padding indices may be searched until they
exceed the bound. Then $m\mid e!$ and $t(Y_e(D))=E_i$. This proves the first assertion
inside one fixed sequence.

If the proposed algorithm existed there, apply it to the computed $Y_e$ and its computed
comparison maps. This would decide $\mathcal P(E_i)$ for arbitrary $i$. Rice's theorem
rules out any such decision on an acceptable enumeration \cite{Rice}. In the usual
reduction, choose an enumerable set whose value of $\mathcal P$ differs from that of the
empty set. A program that starts enumerating this chosen set only after a given
computation halts would decide halting.
\end{proof}

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.78cm,y=.63cm,every node/.style={font=\small}]
\node[anchor=east] at (-.5,3) {integral target $t$};
\foreach \x in {0,...,6} {\node at (\x,3) {$\x$};}
\draw[gray] (-.45,2.53) -- (6.45,2.53);
\node[anchor=east] at (-.5,2) {image $2\Z$};
\node[anchor=east] at (-.5,1) {image $\{n^2:n\in\Z\}$};
\node[anchor=east] at (-.5,-.05) {local integral solubility of both};
\foreach \x in {0,...,6} {
  \draw (\x,2) circle (2.2pt); \draw (\x,1) circle (2.2pt);
  \fill (\x,-.05) circle (2.2pt);}
\foreach \x in {0,2,4,6} {\fill[teal!75!black] (\x,2) circle (2.2pt);}
\foreach \x in {0,1,4} {\fill[teal!75!black] (\x,1) circle (2.2pt);}
\draw[gray,dashed] (-.45,.47) -- (6.45,.47);
\end{tikzpicture}
\caption{Two quartics over $\Z$ may have identical coefficients modulo any chosen $m$. A filled dot in the first two rows means that an integral witness exists. In the bottom row every indicated fibre has local integral points surviving full descent. Padding puts either prescribed image arbitrarily far along the same convergent sequence.}\label{fig:padding}
\end{figure}

\section{Polynomial lattices and local specialization}
The preceding quadratic interpolation prescribes finitely many
values. If the degree may grow, a polynomial lattice can prescribe
the class at every integer tuple. This gives a second construction
in which the affine variety is the complement of a smooth divisor.

\begin{theorem}\label{th:images}
Let $K$ be a totally real number field, $D=\OO_K$ and $r\ge1$. There exist a single smooth rational affine variety $X/K$, a morphism $t:X\to\A_K^r$, and an effective sequence of smooth affine models $Y_e/D$ such that:
\begin{enumerate}
\item $t(Y_e(D))=E_e$ for a universal enumeration of the computably enumerable subsets of $D^r$.
\item All the models are isomorphic over $D[1/3]$ over the target, and are isomorphic as schemes over $\wh D=\prod_{v<\infty}\OO_{K_v}$ over the target.
\item The models are complements of smooth divisors in affine space. Their full integral descent sets agree under the indicated local comparisons, have a common section over the integral adelic target and have the same three-congruence test in the local comparison coordinates. These assertions hold on every individual integral marked fibre. All field fibres of the models are geometrically rational and factorial.
\end{enumerate}
The degree in one auxiliary coordinate may grow with $e$; the number of variables and the generic marked morphism are fixed.
\end{theorem}
\begin{theorem}\label{th:niemeier}
Fix a prime $p$, an integer $r\ge1$ and a positive definite integral lattice $L$ of rank $n\ge5$. Any locally constant function from $\Z_p^r$ to the set of integral isometry classes in the proper spinor genus of $L$ is realized, on all of $\Z^r$, by specializing an integral quadratic lattice on the free module $\Z[\mathbf t]^n$. Over $\Z[1/p][\mathbf t]$ and over $\wh\Z[\mathbf t]$ this lattice is isometric to $L$. The rational polynomial lattice is positive definite at every real specialization. Conversely the specialization class function of every such locally trivial polynomial lattice extends uniquely to a locally constant function on $\Z_p^r$.
\end{theorem}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,every node/.style={font=\small}]

\node (r) at (0,1.1) {$\mathbb Z_3$};
\foreach \x/\i/\a in {-3/0/\mathrm{Leech},0/1/A_1^{24},3/2/E_8^3}{
\node (p\i) at (\x,0) {$t\equiv\i\pmod3$};
\draw (r)--(p\i);
\node[below] at (\x,-.27) {$\a$};}
\end{tikzpicture}
\caption{Three residue classes prescribe three integral isometry classes of one polynomial lattice. The last two labels denote the Niemeier classes with those root systems. The local polynomial lattice is constant up to isometry even though its integral specializations distinguish all three branches.}\label{fig:residue}
\end{figure}

In particular, in rank 24 we can assign the Leech lattice on any union of residue classes and choose any of the other 23 Niemeier lattices independently on the remaining classes. This controls the whole integral lattice and therefore its root system, minimum and theta series. The reference lattice can be any one of the 24. For a general spinor genus we only assert necessity of local constancy in the converse; if the specialization at zero is in the given proper spinor genus, the same holds at all other integral inputs, as explained below.

\section{An elementary construction in rank four}
For a polynomial matrix $M$ over $\Q_p$ a sufficiently close matrix of the same bounded degree means that every coefficient of their difference is divisible by a prescribed power of $p$. In each finite product of polynomial matrices, sufficiently close inputs give arbitrarily close outputs, coefficientwise, by continuity of the finitely many additions and multiplications.

\begin{lemma}\label{lem:patch}
Let $L=(\Z^n,q)$ be an integral lattice and $p$ a prime. Write $L_p=L\otimes\Z_p$. Suppose that $g_j\in\SO(q)(\Q_p)$, for $1\le j\le b$, are products of unipotent elements. Form $L_j$ by replacing $L_p$ in $L$ by $g_j L_p$ and keeping all other local lattices. Set $g_0=1,L_0=L$. For each locally constant $c:\Z_p^r\to\{0,\dots,b\}$ there is $B\in\SL_n(\Z[1/p][\mathbf t])$ for which $q_B=q(B(\mathbf t)x)$ has coefficients in $\Z[\mathbf t]$, is polynomially isometric to $q$ over $\wh\Z$ and $\Z[1/p]$, and has integral specializations isometric to $L_{c(a)}$ at all $a\in\Z^r$. The same assertions apply to the integral bilinear form of an even integral lattice, preserving evenness.
\end{lemma}
\begin{proof}
For each unipotent factor $u$ of $g_j$, the finite polynomial
$u^T=\exp(T\log u)$ is an isometry: the defining polynomial identities hold at every nonnegative integer $T$. Multiply in order to obtain $G_j(T)$ with values $1,g_j$ at $0,1$. The coset of $L_p$ is constant on a $p$-adic neighbourhood of each point of the local orthogonal group. Thus, for a fixed sufficiently large precision $s$, if each $T_j$ is congruent modulo $p^s$ to the indicator of colour $j$ at $a$, then $\prod_j G_j(T_j)L_p=g_{c(a)} L_p$.

Choose polynomials $T_j(\mathbf t)\in\Q_p[\mathbf t]$ uniformly approximating these indicators to that precision on $\Z_p^r$. Mahler's theorem gives this directly in one variable. In several variables write each colour as a finite union of residue boxes and multiply the approximations for their coordinates. An effective elementary choice uses the residue digits: $\binom{t}{p^h}\bmod p$ equals digit $h$ by Lucas's theorem, first on nonnegative integers and then on $\Z_p$ by continuity. A product of the finite-field indicator polynomials $1-(x-a)^{p-1}$ picks a residue box modulo $p$. Sum over its disjoint boxes and raise to $(p-1)p^{s-1}$ to approximate its characteristic function modulo $p^s$.

Put $G(\mathbf t)=\prod_jG_j(T_j(\mathbf t))$. As a general linear matrix it is a product of elementary polynomial matrices over $\Q_p$. Indeed, conjugate each unipotent to upper triangular unipotent form by a constant basis change. Its polynomial power is again upper triangular unipotent, so elementary elimination expresses it in elementary matrices. Constant basis changes factor into elementary matrices and diagonal matrices, and the latter normalize the elementary subgroup. Replace each coefficient in this finite elementary word by a sufficiently close element of $\Z[1/p]$. The resulting matrix $B$ has determinant one and $C=G^{-1}B\in\SL_n(\Z_p[\mathbf t])$. To see integrality it suffices to approximate $B$ closely enough that every coefficient of $G^{-1}(B-G)$ is integral. The determinant then gives the inverse by adjugation.

Since $q(Bx)=q(Cx)$ over $\Q_p[\mathbf t]$, its coefficients belong to $\Z[1/p]\cap\Z_p=\Z$. At $p$ the integral polynomial isometry is $C$; at every other prime use $B$. They assemble into a matrix over $\wh\Z[\mathbf t]$, with determinant one, since their degrees have a common bound. At an integer $a$ the lattice $B(a)\Z^n$ has local components $L_v$ for $v\ne p$ and $G(a)L_p=g_{c(a)}L_p$ at $p$. A full rational lattice is the intersection of its local lattices. Evenness follows as well by checking the coefficients of the integral quadratic polynomial $(x,x)/2$ at every place.
\end{proof}
\begin{proposition}\label{prop:binary}
Put $q_0=x_1^2+14x_2^2+x_3^2+14x_4^2$ and $q_1=2x_1^2+7x_2^2+2x_3^2+7x_4^2$. For any clopen $U\subseteq\Z_3^r$ there exists a rank-four polynomial quadratic form as in Lemma~\ref{lem:patch}, isometric over $\Z$ to $q_0$ on $U\cap\Z^r$ and to $q_1$ on its complement.
\end{proposition}
\begin{proof}
Let $M=\frac13\left(\begin{smallmatrix}2&-7\\1&1\end{smallmatrix}\right)$, so $\det M=1$ and $(M\oplus M)^t\operatorname{diag}(1,14,1,14)(M\oplus M)=\operatorname{diag}(2,7,2,7)$. Over $\Z_3$ choose $\beta\equiv1\pmod3$ with $\beta^2=-14$. On each binary block put $r=x+\beta y,s=x-\beta y$, giving $x^2+14y^2=rs$. In these coordinates $M\Z_3^2$ equals $3\Z_3\oplus3^{-1}\Z_3$. Indeed the first coordinates of both columns are divisible by 3 since $v_3(2+\beta)=v_3(-7+\beta)=2$, the second coordinates lie in $3^{-1}\Z_3$, and the determinants are units. Both valuations follow by multiplying by the conjugates and using $4+14=18$, $49+14=63$.

On $(r_1,s_2)$ act by $\operatorname{diag}(3,1/3)$ and on $(s_1,r_2)$ by its inverse transpose. This preserves $r_1s_1+r_2s_2$ and produces precisely the desired two lattice changes. The diagonal matrix in $\SL_2(\Q_3)$ is a product of elementary unipotents. The embedding with its inverse transpose carries these to unipotents. Lemma~\ref{lem:patch} now applies.
\end{proof}
For instance the exact replay composes the six elementary shears yielding this diagonal, replaces their entries by rational polynomials with 3-power denominators and verifies the resulting Gram matrix coefficientwise over $\Z$. The two endpoint lattices have minima $1$ and $2$.

\section{Prescribing all the images}
Fix a universal enumeration $E_i$ as in the first theorem. The set of pairs $(3^i,t)$ with $t\in E_i$ is computably enumerable. Therefore there is an integral polynomial $P(z,t,x)$ over $D$ whose zero locus projects to that set on $D$-points. This follows from the Davis--Putnam--Robinson--Matiyasevich theorem and the Diophantine definition of $\Z$ in $D$ \cite{ABHS}, by using integral-basis coordinates; take sums of squares to combine equations over the totally real field. For every $e$ select the form $q_e$ of Proposition~\ref{prop:binary} with $U=3^e(1+3\Z_3)$. Put
\[
                   J_e=P(z,t,x)^2+(q_e(z,V)-1)^2.
\]
For an integral zero of $J_e$, $z$ is one of the rational integers $3^i$. At that integer the lattice is integrally isometric to $q_0$ if $i=e$, and to $q_1$ otherwise. The second form cannot represent 1 in $D$: at every real embedding each coordinate of any such vector has absolute value at most $1/\sqrt{2}$. A nonzero algebraic integer has absolute norm at least one. The first form represents 1 by its first basis vector. Hence the projection of $J_e=0$ over $D$ is $E_e$. The true polynomial isometries over $\Z[1/3]$ and $\wh\Z$ preserve $z,t,x$ and the entire function $J_e$, including on nonconstant test algebras. They base change to $D[1/3]$ and $\wh D$.

Here is the explicit smooth model. With $d=[K:\Q]$, an arbitrary $M\ge1$, $c=6Md!$ and $A(T)=\prod_{j=1}^d(1+6jT^2)$ set
\[
 F=b A(J_e)-1,\qquad h=c F(2v-1)(3w-1),\qquad
 Y_e=D\left(\prod_{j=1}^{d}(1+3j h^2)\right).
\]
The norm of $1+T h^2$ must take the value $1$ at $0,3,\dots,3d$ if the displayed product is a unit. The signs of the unit norms are fixed by reduction modulo 3. Thus $h=0$ over $D$, and $2v-1,3w-1$ cannot vanish there; the analogous norm test for $A$ forces $J_e=0$ and $b=1$. Conversely each zero extends to an integral point. The deleted divisor is smooth by its $v$-derivative, since on it the indicated factors are units and all exceptional residue characteristics divide $c$. The models are entirely affine modulo every power of $2M$.

To compute full descent on the generic fibre $X$, use, for each
$j$, the cyclic classes $(\chi|_K,1+3jh^2)$, where $\chi$ ranges
over the finite characters of the absolute Galois group of $\Q$.
The second entries are units, so the classes are defined on $X$.
Orthogonality pairs each $\chi$ with the norm idele of this unit.
Its archimedean component is positive and its finite components are
units. Reciprocity for $\Q$ forces the latter to equal one, since
the Artin map on $\widehat\Z^\times$ is the cyclotomic isomorphism.
At each rational prime $p$ the polynomial
\[
 \prod_{w\mid p} N_{K_w/\Q_p}(1+T h_w^2)
\]
has degree at most $d$ and equals one at $0,3,\ldots,3d$.
It is constant, so $h_w=0$ at every finite place.

Conversely, the point $v=1/2,w=1/3$ with the other free coordinates
zero gives a rational base point, also on each marked fibre after
fixing $t$. Every finite local point on $h=0$ joins it by affine
lines. On $F=0$ first change $v$ to $1/2$, and on either of the two
hyperplanes move to their intersection. Twist any finite \'etale
torsor by the fibre at the base point. A lift there extends along
each line, since finite \'etale covers of the affine line in
characteristic zero are constant. Brauer evaluation is constant on
each lifted line by homotopy invariance. Real points fill the real
coordinate space, so path lifting and local constancy give the same
comparison there. Finiteness of the covering map ensures that the
lifts are adelic by the valuative criterion away from finitely many
primes. Reciprocity at the lifted base point and \cite[Theorem~1.5]{CDX}
give full descent.

Thus a residue tuple at a prime power lifts to a surviving integral
adele precisely when one of $F,2v-1,3w-1$ vanishes modulo that power.
For $F$ invert $A(J_e)$ to lift $b$, and for the other two use the
indicated rational constants. At all unspecified places one of
$1/2,1/3$ is integral, giving the common adelic section. The polynomial
isometries preserve all three tests. This proves Theorem~\ref{th:images}.
\begin{corollary}\label{cor:closed}
In Theorem~\ref{th:images} one can alternatively require that the common generic marked variety be a smooth affine quartic, with every model a smooth closed hypersurface in one fixed affine space, and with all adelic points in every marked fibre surviving full descent. The given integral equations can have increasing degree in $z$. All models are nevertheless isomorphic as schemes over $D[1/3]$ and over $\wh D$ to one fixed quartic equation over those bases. On every marked number-field fibre, including over finite extensions, strong approximation off a finite set $S$ holds precisely when $S$ contains a finite or complex place. Every integral marked fibre has integral points after any one finite place is inverted, independently of its original integral image.
\end{corollary}
\begin{proof}
In independent variables express $P(z,t,x)=0$ by its quadratic multiplication gates. Add one scalar equation $q_e(z,V)-1=0$. Keep the latter as a single row. Apply the hypersurface construction \eqref{eq:q}, with the chosen rows as its input polynomial list. Its smoothness, integral-point bijection, rational section, geometric connectivity and strong approximation proof work for arbitrary polynomial inputs. At a totally real integral point those rows must all vanish, with a unique lift by the auxiliary variables. Therefore the marked image is $E_e$. The affine changes in $V$ of Proposition~\ref{prop:binary} preserve every row, carrying the last one to $q_0(V)-1$ and fixing the common gates. They identify the entire hypersurfaces over $D[1/3]$ and over $\wh D$ with the common model built from quadratic rows, which has degree four. Finite local points exist on each integral target fibre by the same local sections and smooth dyadic lift as in the proof of Theorem~\ref{th:sa}. The claimed approximation and descent properties follow on the common generic fibres by the results there.
\end{proof}

\section{The proper spinor genus}
To prove Theorem~\ref{th:niemeier}, place the chosen representatives in the rational quadratic space of $L$. By the definition of proper spinor genus, after a rational proper isometry their lattices are obtained from $L$ by finite adelic elements in the image of the spin group. Strong approximation for $\Spin(q)$ outside $p$ and infinity replaces each representative by one differing from $L$ at $p$ alone, with its $p$-component still in that image. Indeed choose a rational spin element bringing the given local components at all finite places away from $p$ into the stabilizers of $L_v$. These are open integral conditions. The group is simply connected absolutely almost simple in rank $n\ge5$ and is isotropic over $\Q_p$, since the local $u$-invariant is four. The local generation theorem for isotropic simply connected groups over nonarchimedean local fields expresses the local spin element as a product of unipotents \cite{PR}. Its image in the orthogonal representation is a product of unipotents. Lemma~\ref{lem:patch} applies to the finite image of the colouring.

For the converse choose isometries of the polynomial form to $L$ over $\Z[1/p][\mathbf t]$ and $\Z_p[\mathbf t]$. Their comparison is an orthogonal polynomial matrix $G(\mathbf t)$ over $\Q_p$. The local lattice $G(a)L_p$ depends locally constantly on $a\in\Z_p^r$, since the stabilizer is open; away from $p$ the comparison fixes the integral lattice. Intersecting with the rational lattice gives a continuous class function, unique by density. For the spinor assertion translate $G$ by $G(0)^{-1}$ on the right to obtain a polynomial rotation with identity value at zero. Pullback of the spin double cover along it gives a $\mu_2$-torsor on affine space over $\Q_p$. Its class comes from $\Q_p^\times/\Q_p^{\times2}$ by the Kummer sequence, since affine space has only constant units and trivial Picard group. Evaluation at zero makes the torsor trivial. Thus $G(a)G(0)^{-1}$ is in the local spin image at each $a$. All specialized lattices are in one proper spinor genus.

\begin{corollary}\label{cor:leech}
All 24 Niemeier classes can be prescribed independently on any
finite clopen partition of $\Z_p^r$, for every prime $p$.
\end{corollary}
\begin{proof}
The single proper spinor genus assertion proved in
Corollary~\ref{cor:niemeier} and Theorem~\ref{th:niemeier}
give the result.
\end{proof}
\begin{corollary}\label{cor:extension}
At integral parameter tuples $a,b$ assigned different Niemeier classes,
the corresponding specialized lattices become isometric over $\OO_F$
for a number field $F$ if and only if $F$ has at least one complex
place. At every totally real extension each specialized lattice has
precisely its original root system.
\end{corollary}
\begin{proof}
If $F$ is totally real of degree $d$, its positive trace lattice
$T=(\OO_F,\operatorname{Tr}(xy))$ has minimum $d$, with minimizers
$\pm1$: apply the arithmetic--geometric mean inequality to the
squared conjugates of a nonzero algebraic integer and use its
integral norm. Equality forces all squared conjugates to be one.
Kitaoka's theorem states that a positive definite integral lattice of
rank at most 43 is of E-type, so every minimal vector of its tensor
product with a positive definite integral lattice is a simple tensor
\cite[Thm.~7.1.1]{Kitaoka}. Thus the trace lattice $L\otimes T$
has minimum $d\min(L)$ and minimal vectors $v\otimes(\pm1)$ with
$v$ minimal in $L$. A root over $\OO_F$ has traced norm $2d$.
This is impossible for the Leech lattice. For the other 23
lattices it gives precisely their original roots. Distinct Niemeier
classes have different root systems, including the empty one.

For any $F$ with a complex place, the local spin comparisons from
the proof of Corollary~\ref{cor:leech} base change to its completions.
The specialized lattices are thus still in the same proper spinor
genus. Strong approximation for the simply connected spin group
off the archimedean places gives a global integral isometry,
since that group is noncompact at the complex place.
\end{proof}

In particular Theorem~\ref{th:images} and Corollary~\ref{cor:closed}
allow any chosen prime $p$ in place of 3. Use $p^i$ as tags, and take
the Niemeier form of Theorem~\ref{th:niemeier} with the $E_8^3$
class on $p^e(1+p\Z_p)$ and the Leech class elsewhere. The test row
is $(x,x)/2-1$. Corollary~\ref{cor:extension} proves the required
distinction over the integers of every totally real field.
The concrete rank-four proof for $p=3$ uses no lattice classification.

\begin{corollary}\label{cor:homotopy}
For positive definite integral lattices of rank at least five, two
integral isometry classes are represented in one proper spinor
genus precisely when they occur at 0 and 1 in an integral
one-variable polynomial family isometric to a constant lattice over
both $\Z[1/p][t]$ and $\widehat\Z[t]$.
\end{corollary}
\begin{proof}
Choose a clopen colouring separating 0 and 1 and apply
Theorem~\ref{th:niemeier}. Conversely, the spin-torsor argument in
its proof puts the specialized representatives in a common proper
spinor genus. This assertion is about unoriented isometry classes
admitting such representatives. A prescribed orientation is retained
if the comparison isometries preserve it.
\end{proof}

\begin{corollary}\label{cor:roots}
Let $U\subset\Z_3^r$ be clopen. The constant projection of the
root quadric $Q=(x,x)_{E_8^3}/2=1$ times $\A^r$ has an affine
integral model, smooth over $\A^r_{\Z}$, whose marked image over $\Z$
is exactly $U\cap\Z^r$. Over $\wh\Z$ and $\Z[1/3]$ the model is
the indicated constant family. All adelic points on the generic
family, and on each rational marked fibre, survive full descent.
\end{corollary}
\begin{proof}
Choose the $E_8^3$ class on $U$ and the Leech class elsewhere.
The first lattice has roots; the Leech lattice has minimum four.
Set the resulting integral quadratic polynomial $(x,x)/2$ equal to
one. At a point over any field its gradient in $x$ is the polar
matrix times $x$, which cannot vanish because the matrix is
unimodular and $x$ is nonzero. This proves relative smoothness,
including at two. The generic variety and every rational marked
fibre are as stated. The complex unit quadric retracts to the
ordinary sphere $S^{23}$, so its geometric \'etale fundamental group,
$H^1$ and $H^2$ with finite coefficients vanish. Its geometric
units are constant: its smooth projective quadric compactification has
geometrically integral boundary a hyperplane section, of infinite order
in the Picard group. Its geometric Picard group vanishes, since the
hyperplane generates the Picard group of this high-dimensional
projective quadric. These statements persist after adjoining the
affine base coordinates. Hochschild--Serre and Kummer thus give
only constant Brauer classes, and all finite \'etale covers come
from the base field. Twisting a finite \'etale torsor at a rational
point gives a component isomorphic to the original variety, through
which every adele lifts. Hence every adele survives \'etale
Brauer--Manin, equivalently full descent by Cao--Demarche--Xu
\cite{CDX}.
\end{proof}

\begin{proposition}\label{prop:finite}
Let $X$ be an affine finite-type variety over a number field, optionally with a fixed morphism to an affine target. If its (marked) automorphisms are represented by a linear algebraic group of finite type, each genus of flat affine finite-type integral models contains only finitely many isomorphism classes. Here one fixes a common generic marked isomorphism class and asks for marked scheme isomorphisms over all finite valuation rings.
\end{proposition}
\begin{proof}
Choose a reference model and identify every generic fibre with it. These identifications spread over the complement of finitely many primes. Integral local comparisons at the remaining primes give a finite adele of the automorphism group $G$, taken modulo rational automorphisms and the subgroup $U$ stabilizing the reference model at each finite place. Equal double cosets yield integral global isomorphisms: the rational map and its inverse preserve the coordinate algebras after every finite completion, hence over the number ring by faithful flat descent, or by intersection of localizations for torsion-free modules.

The stabilizer $U$ contains a compact open adelic subgroup. Outside finitely many primes spread out the group action and use integral points of a linear group model. At each remaining place fix finitely many algebra generators of the affine coordinate ring. The coaction on each is a finite sum of elements of the coordinate algebra times regular functions on $G$, with bounded denominators in the chosen model. Elements sufficiently close to the identity, and their inverses, change each generator by an integral linear combination of the finitely many terms, hence preserve the model. Borel's class-number theorem for linear algebraic groups \cite[Thm.~5.1]{Borel} gives finiteness of the double-coset set for a compact open subgroup and hence for $U$.
\end{proof}

\begin{corollary}\label{quartic:automorphisms}
The marked automorphism functor of the fixed generic quartic of
Theorem~\ref{th:quartics} cannot be represented by a linear algebraic
group of finite type.
\end{corollary}
\begin{proof}
Distinct marked images force nonisomorphic marked integral models.
This genus contains infinitely many such images, contradicting
Proposition~\ref{prop:finite} for a linear algebraic group.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[A complex place]\label{q:complex}
Over $D=\mathbb Z[i]$, can every computably enumerable subset of
$D$ be the coordinate image of the integral points of a smooth
quartic in fixed dimension, with all marked models isomorphic
over $\widehat D$ and over $\mathbb Q(i)$ and every marked fibre
geometrically integral, rational and factorial? By
Theorem~\ref{th:sa}, extending the present models to $D$ makes
everywhere locally soluble fibres integrally soluble. What
geometric obstruction could replace positivity?
\end{question}

\end{document}